\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm D}
\newcommand{\nn}{\mathrm N}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Nonuniqueness of stationary 2-dependent 3-colorings of the integers}}
\title{Nonuniqueness of stationary 2-dependent\\3-colorings of the integers}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We construct two stationary proper 3-colorings of the integers for which the
past and future are independent across a gap of two sites. They assign
probabilities $131/1944$ and $1/15$ to the word $010$, answering a
uniqueness question of Holroyd and Liggett. The first law is defined by
three square-zero matrices on a space with a finite core and three infinite
rays. The square of the average matrix has rank one, giving the required
independence. To prove that all word weights are nonnegative we control
the state each time a third color occurs. The proof combines finite
inequalities over $\mathbb Q(\sqrt 2)$ with uniform estimates for two
discrete heat kernels.
\end{abstract}

\section{The question and the two laws}

Let $\C=\Z/3\Z=\{0,1,2\}$ and let $(X_i)_{i\in\Z}$ be the coordinates on
$\C^{\Z}$ with its product $\sigma$-algebra. A law is \emph{stationary} if it
is invariant under unit translation, and a \emph{proper coloring} if almost
surely $X_j\ne X_{j+1}$ for every $j$. It is \emph{2-dependent} if for each
$i\in\Z$ the two $\sigma$-algebras
\[
  \sigma(X_j:j\le i-1)\qquad\text{and}\qquad \sigma(X_j:j\ge i+2)
\]
are independent. Holroyd and Liggett constructed such a law and asked
whether it is unique \cite[Theorem~1 and Open Problems~(i)]{HL}.
Holroyd, Hutchcroft and Levy also discussed uniqueness in this critical
case \cite[p.~6 of the preprint]{HHL}.

\begin{theorem}\label{main}
There are stationary 2-dependent proper 3-coloring laws $\mu$ and $\nu$
on $\C^\Z$ for which
\[
  \mu((X_0,X_1,X_2)=(0,1,0))=\frac{131}{1944},\qquad
  \nu((X_0,X_1,X_2)=(0,1,0))=\frac1{15}.
\]
\end{theorem}

The same relabeling $a\mapsto a+1$ in ordinary integers gives both laws on
$\{1,2,3\}^\Z$, with the distinguishing word $121$. We give a short proof
for the deletion construction of $\nu$ and then specify $\mu$ by matrix
products. The matrices have entries of both signs. The main issue is to
prove strict positivity of one linear functional after every proper word.
A word can alternate between two colors for an arbitrarily long time. We
give bounds that are uniform in this length and use them at successive
visits to the third color.

\subsection{From words to two-sided processes}

Write $\eps$ for the empty word. A finite word is proper when successive
letters differ. We use the following criterion for a function $F$ on words
that vanishes on improper words.

\begin{lemma}\label{criterion}
Suppose $F\ge0$, $F(\eps)=1$, and for all finite words $u,w$,
\begin{equation}\label{compat}
  \sum_{a\in\C}F(aw)=F(w)=\sum_{a\in\C}F(wa),\qquad
  \sum_{a,b\in\C}F(uabw)=F(u)F(w).
\end{equation}
Then $F$ gives the interval probabilities of a stationary 2-dependent
proper coloring on $\C^\Z$.
\end{lemma}

\begin{proof}
Assign mass $F(w)$ to the configuration $w$ on each interval of length
$|w|$. The first two sums give normalization and consistency under shrinking
an interval at either end. Projecting from any enclosing interval gives
consistent laws on all finite subsets, as one sees by taking a common
enclosing interval. Kolmogorov's extension theorem applies to the finite
discrete alphabet. The law is stationary since interval cylinders determine
it. Each adjacent equality has probability zero, so their countable union
has probability zero.

Fix $i$. Any finite cylinder on the left can be written as a disjoint union
of words on some $[m,i-1]$, and any finite cylinder on the right as a
disjoint union on some $[i+2,n]$. Summing over sites $i,i+1$ gives
independence for these cylinders by the last identity in \eqref{compat}.
Each collection of cylinders is a generating $\pi$-system. Apply the
$\pi$-$\lambda$ theorem first on the right with a fixed left cylinder,
then on the left with a fixed right event, to obtain the stated independence.
\end{proof}

\subsection{The deletion law}

Use the three-color deletion recursion of \cite[(17)]{HL}. Put $F(\eps)=1$,
set $F$ to zero on improper words, and for proper $w$ of length $n\ge1$
put
\begin{equation}\label{del}
   (n+2)F(w)=\sum_{h=1}^n F(w^{\widehat h}),
\end{equation}
where the superscript deletes the indicated position. This is nonnegative
and invariant under reversal, and $F(a)=1/3$ for each letter.

For right consistency use induction on $n$, starting with the empty word.
For nonempty proper $w$ sum \eqref{del} for $wa$ over the two choices
of $a$ different from the last letter of $w$. Deleting $a$ contributes
$2F(w)$. Deleting the last letter of $w$ contributes $F(w^-)-F(w)$ by
induction, where $w^-$ omits this letter. The subtraction excludes precisely
the forbidden extension. Deleting any earlier position $h$ contributes
$F(w^{\widehat h})$, since the last letter is retained and an improper
deletion has no proper extension. Thus
\[
 (n+3)\sum_a F(wa)=2F(w)-F(w)+(n+2)F(w).
\]
This proves right consistency, and reversal gives left consistency.
Improper words have only improper extensions.

For the last identity in \eqref{compat} induct on $m+n$, where
$m=|u|$ and $n=|w|$. Empty sides follow by consistency and improper sides
give zero. For proper nonempty sides put $J=\sum_a F(uaw)$. Sum
\eqref{del} over pairs $a,b$ for which $uabw$ is proper. Deletions in
$u$ contribute $(m+2)F(u)F(w)-J$. Indeed, away from the last letter of
$u$ the induction hypothesis applies directly after deletion. At the last
letter, the shorter sum $F(u^-)F(w)$ includes the forbidden choice
$a$ equal to the deleted letter, contributing exactly $J$. This also
covers $m=1$. The deletions in $w$ contribute $(n+2)F(u)F(w)-J$ by
reversal. Deleting $a$ contributes $J$, since each proper $ubw$ admits
exactly one insertion between the last letter of $u$ and $b$. Deleting
$b$ contributes another $J$. The sum is $(m+n+4)F(u)F(w)$, proving the
identity after division. Lemma~\ref{criterion} gives $\nu$, and
\eqref{del} gives $F(01)=F(10)=1/6$ and $F(010)=1/15$.

\section{Matrices on three rays}\label{matrices}

Work on finitely supported real columns with coordinates $r_{i,h}$ for
$i\in\C$, $h=0,1,\ldots$, and three more coordinates $y_i$.
Write $x_i=r_{i,0}$ and call $(x_0,x_1,x_2,y_0,y_1,y_2)$ the core. Set
$s=\sqrt2$ and $c=s/2$. For $i\in\C$ put $j=i+1$, $k=i-1$ modulo three.
Define $A_i$ by the following disjoint blocks, with the listed order of
coordinates for both rows and columns.
\begin{align*}
 (x_i,y_i,y_j,y_k)\quad &
 N=\begin{pmatrix}
 0&1&0&0\\
 0&0&0&0\\
 1&1-c&c&-c\\
 1&1+c&c&-c
 \end{pmatrix},\\[3pt]
 (r_{i,2m+1},r_{i,2m+2})\quad &
 K=\tfrac12\begin{pmatrix}1&1\\-1&-1\end{pmatrix},\\[2pt]
 (r_{a,2m},r_{a,2m+1}),\quad a\ne i\quad &
 L_\sigma=\tfrac12\begin{pmatrix}1&-\sigma\\\sigma&-1\end{pmatrix},
 \quad \sigma\in\{-1,1\},\quad i=a+\sigma.
\end{align*}
Here $m\ge0$. Each matrix increases the depth of the support by at most
one. Let $v$ have core $(1,1,1,2,2,2)$ and all other coordinates zero.
For a state $z$ put
\[
 q(z)=\tfrac12\sum_{i\in\C}(x_i+y_i),\qquad
 \ell(z)=\tfrac29 q(z).
\]
The word function proposed for $\mu$ is
\begin{equation}\label{matrixlaw}
    p(w)=3^{-|w|}\ell A_w v,\qquad
    A_{i_1\cdots i_n}=A_{i_1}\cdots A_{i_n},\qquad A_\eps=I.
\end{equation}

\begin{lemma}\label{identities}
We have $p(\eps)=1$, $p(w)=0$ on improper words, and $p$ satisfies
\eqref{compat}.
\end{lemma}
\begin{proof}
Each block squares to zero. In the four-dimensional block the last two
outputs differ by $-2cy_i$ and the first two are $y_i,0$, so applying
the block again gives zero by $2c^2=1$. Hence $A_i^2=0$.

Let $S=\sum_i A_i$ and $E=S/3$. Since
$L_++L_-=\operatorname{diag}(1,-1)$, the core separates from all
positive depths in $S$. On each positive-depth pair starting at odd
depth, the block of $S$ is
$\operatorname{diag}(-1,1)+K=\frac12
\left(\begin{smallmatrix}-1&1\\-1&1\end{smallmatrix}\right)$,
again square-zero. Writing $J$ for the $3$ by $3$ all-ones matrix gives
\[
 S_{\rm core}=\begin{pmatrix}I&I\\J-I&J-I\end{pmatrix},\qquad
 S_{\rm core}^2=\begin{pmatrix}J&J\\2J&2J\end{pmatrix}.
\]
Consequently $\ell v=1$, $Ev=v$, $\ell E=\ell$ and $E^2=v\ell$.
Summing a letter inserts $E$ into \eqref{matrixlaw}. In particular two
omitted sites insert $E^2$, factoring the weight for the two entire words.
\end{proof}

The distinguishing value needs only a few coordinates. The cores of
successive products are
\[
\begin{array}{c|ccc|ccc}
 &x_0&x_1&x_2&y_0&y_1&y_2\\\hline
 A_0v&2&1/2&1/2&0&3-s&3+s\\
 A_1A_0v&1&3-s&1/2&7/2+2s&0&11/2-s\\
 A_0A_1A_0v&7/2+2s&11/8-s/2&1/2&0&7/2-5s/2&15/2+s
\end{array}
\]
The depth-one triples after the first and second steps are
$(0,-1/2,1/2)$ and $(1,-1/4,-1/2)$. The last core sums to $131/8$,
giving $p(010)=131/(8\cdot9\cdot27)=131/1944$.
It remains to establish positivity for all proper words.

\section{Returning to a third color}\label{boxes}

Read the matrices in order of action on the column, from the right end of
the word. Simultaneous cyclic changes of all labels preserve the construction.
After each step relabel the most recent color as $0$ by cyclic translation.
For $d\in\{0,1\}$ let $P_d$ act by $A_{1+d}$ followed by subtracting
$1+d$ from all color indices. Direction $0$ is a step of $+1$ in $\C$,
and direction $1$ is a step of $-1$. If the preceding direction is $d$,
the preceding color in the current labels is $2-d$. A step $P_{1-d}$
therefore returns to that color, continuing an \emph{alternation}.
A step $P_d$ uses the third color. Call this a \emph{turn}.

Every relabeled state after a letter satisfies
\begin{equation}\label{shape}
 y_0=0,\qquad x_0=c(y_2-y_1),\qquad
 r_{i,h+1}=\begin{cases}r_{i,h}&i=2,\\-r_{i,h}&i=0,1,\end{cases}
\end{equation}
where $h$ ranges over odd positive depths for $i=0$ and even nonnegative
depths for $i=1,2$. This follows from the images of the three types of
blocks.

\subsection{Two boxes}

All terminating decimals below denote exact rationals. Define the columns
\[
 U=(x_1,x_2,y_1,r_{0,1})\T,\qquad
 V=(r_{0,3},r_{1,2},r_{2,2})\T.
\]
Use the matrices
{\small
\[
 R_0=\begin{pmatrix}
 -3855&-7318&2574&4996\\
 6638&1722&5428&4849\\
 2761&-4726&4453&-7086\\
 -5784&4598&6640&-1148
 \end{pmatrix},\qquad
 R_1=\begin{pmatrix}
 -7505&-3094&286&-5833\\
 -4140&-4162&-3349&7370\\
 3824&-3563&-7812&-3414\\
 -3452&7772&-5261&60
 \end{pmatrix}
\]}
and the bounds
\begin{equation}\label{table}
\begin{array}{c|rrrr|rrr}
 &1&2&3&4&5&6&7\\\hline
 l_0&-45&2869&1525&990&-287&-767&-500\\
 h_0&686&3883&3228&5678&414&398&535\\
 l_1&-2034&-2148&-2072&-2528&-355&-717&-531\\
 h_1&-1449&-942&309&789&318&400&473
\end{array}
\end{equation}
Let $\B_d$ consist of states with \eqref{shape}, $q>0$, and
\begin{equation}\label{box}
 l_d q\ \le\ \binom{R_d U}{10000 V}\ \le\ h_d q,\qquad
 |r_{i,h}|\le .035 q\quad(h\ge b_i),\qquad (b_0,b_1,b_2)=(5,4,4),
\end{equation}
with componentwise inequalities. These are boxes on taking the section
$q=1$. Indeed, choose the seven coordinates in the middle of \eqref{box}
independently within \eqref{table}, and use $R_d^{-1}$ on the first four.
The determinants of $R_0,R_1$ are respectively $10000325958438702$
and $-10000039192125046$. Recover
\begin{equation}\label{recover}
 y_2=\frac{2-x_1-x_2-(1-c)y_1}{1+c},\qquad x_0=c(y_2-y_1).
\end{equation}
Choose the first coordinate of each remaining pair independently in
$[-.035,.035]$ subject to finite support. Equation~\eqref{shape} supplies
the other members of the pairs.

\begin{lemma}\label{entry}
After any two different letters the relabeled state belongs to $\B_d$,
where $d$ is the direction from the first to the second letter in order
of action.
\end{lemma}
\begin{proof}
The state is $A_0A_{2-d}v$. The blocks give
\[
\begin{array}{c|ccc|ccc|c}
 d&x_0&x_1&x_2&y_0&y_1&y_2&r_{0,1}\\\hline
 0&3-s&1/2&1&0&11/2-s&7/2+2s&-1/4\\
 1&3+s&1&1/2&0&7/2-2s&11/2+s&1/4
\end{array}
\]
In both cases $q=27/4$. The first step reaches at most depth one, so the
second step leaves $V=0$ and all deeper pairs zero. Substitution using
$1.41421356<s<1.41421357$ gives the following open intervals for
$R_dU/q$.
\[
\begin{array}{c|rrrr}
 d&1&2&3&4\\\hline
 0&(3,4)&(3852,3853)&(2462,2463)&(4314,4315)\\
 1&(-1529,-1528)&(-982,-981)&(-602,-601)&(-457,-456)
\end{array}
\]
These lie within \eqref{table}.
\end{proof}

\begin{proposition}\label{return}
Let $z\in\B_j$, and start with $z_0=z$ and direction $d_0=j$.
Continue alternating by setting $d_{m+1}=1-d_m$ and
$z_{m+1}=P_{d_{m+1}}z_m$. For every $m\ge0$,
\[
     q(z_m)>0,\qquad P_{d_m}z_m\in\B_{d_m}.
\]
\end{proposition}

We prove the proposition in Sections~\ref{short}--\ref{long}. First we
explain why it suffices.

\begin{proof}[Proof of Theorem~\ref{main} given Proposition~\ref{return}]
For a proper word of length at least two, start with Lemma~\ref{entry}.
Break the remaining steps into stretches of alternation, each followed
by a turn except for the final stretch. Any stretch can have length zero.
Proposition~\ref{return} gives membership in the next box after each turn
and $q>0$ at the end. Relabeling preserves $q$. For single letters
$\ell A_i v=1$ by cyclic invariance and Lemma~\ref{identities}.
Thus $p$ is positive on every proper word. Lemmas~\ref{identities}
and~\ref{criterion} now give $\mu$. The two probabilities computed above
differ by $7/9720$.
\end{proof}

\section{The finite check through 501 steps}\label{short}

Since the boxes are invariant under multiplication by positive scalars and
all updates are linear, normalize $q(z)=1$ in Proposition~\ref{return}. For $0\le m\le501$ our
finite computation gives, with $d=d_m$, $u=z_m$ and $w=P_du$,
\begin{equation}\label{shortbounds}
 q(u)>0,\qquad |r_{i,9}(u)|<.049\quad(i\in\C),\qquad q(w)>7/5,
\end{equation}
and all of \eqref{box} for $w$ in direction $d$ through depth nine.
We give the full computation as a list of linear tests and a loop, so it
can be reproduced using only arithmetic in $\mathbb Q(s)$.

For a finite row $f$, let $\operatorname{min}_j(f)$ denote its minimum
on $\B_j$ at $q=1$. To evaluate it substitute \eqref{recover},
\eqref{shape}, and $U=R_j^{-1}\xi$ into $f$. The four components of
$\xi$ use the first four intervals of \eqref{table}. The three entries
of $V$ use the last three divided by $10000$. The remaining independent
coordinates use $[-.035,.035]$. For the resulting affine form use
\begin{equation}\label{minimum}
 \min\left(a+\sum_k c_k u_k\right)
 =a+\sum_k\min(c_k L_k,c_k H_k),\qquad L_k\le u_k\le H_k.
\end{equation}
Only finitely many pairs have nonzero coefficients. Set all untouched
pairs to zero, so finite support does not affect the minimum.

Here is the list of pairs $(f,B)$ in direction $d$, interpreted as
$f(u)>B$. A row composed with $P_d$ is evaluated on $w$.
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Row $f$ & $B$ & Number\\\midrule
$q$ & $0$ & 1\\
$\pm r_{i,9}$ for $i\in\C$ & $-.049$ & 6\\
$qP_d$ & $7/5$ & 1\\
$(G-lq)P_d,\ (hq-G)P_d$ for each triple below & $0$ & 32\\
\bottomrule
\end{tabular}
\end{center}
Use seven triples $(G,l,h)$ from the entries of $(R_dU,10000V)$ and
their corresponding bounds in \eqref{table}. Use nine further triples
$(10000 r_{i,a},-350,350)$ for $a=b_i,b_i+2,b_i+4$, $i\in\C$. By
\eqref{shape} these cover all required coordinates through depth nine.

\begin{center}
\begin{minipage}{.91\linewidth}
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
\textbf{for} $d=0,1$\\
\>\textbf{for} each of the 40 pairs $(f,B)$ in direction $d$\\
\>\>$g\gets f$, \quad $j\gets d$\\
\>\>\textbf{for} $m=0,\ldots,501$\\
\>\>\>\textbf{assert} $\operatorname{min}_j(g)>B$\\
\>\>\>$g\gets gP_j$, \quad $j\gets1-j$
\end{tabbing}
\end{minipage}
\end{center}
For fixed final direction $d$, prepending one alternating step to the
current stretch uses its current starting direction $j$ as that step's
direction, with new starting direction $1-j$. This proves the loop
invariant $g(z)=f(z_m)$ for the indicated starting box. Row multiplication
is finite since each step can add at most one to the largest depth.
The loop gives $20\,080$ strict comparisons in each direction, all true.
One may compare $a+bs$ with zero by comparing $a^2$ and $2b^2$ when
the signs differ. Appendix~\ref{code} gives explicit row updates.

For each starting state, all depths at least nine of $z_m$ satisfy
the $.049$ bound throughout this range. At $m=0$ this follows from
\eqref{box}. Each later value at depth at least ten is a signed half-sum
of two previous values of depth at least nine, and the new depth nine is
covered by \eqref{shortbounds}. The same half-sum bound applies at depths
at least ten of $w$. Since $.049=.035\cdot(7/5)$, this completes the
short case of Proposition~\ref{return}.

\section{Alternating products and two heat kernels}\label{heat}

To control longer stretches, first suppose the current direction is $1$,
so the most recent color is $0$ and the preceding color is $1$.
Two alternating steps in these fixed labels act by $A_0 A_1$. They
restore ray $2$ exactly, since each of its pairs goes from $(a,a)$ to
$(a,-a)$ and back. On the other coordinates put
\[
 x=x_0,\qquad y=y_1,\qquad
 \alpha_l=(-1)^l r_{0,2l+1},\qquad \beta_l=r_{1,2l}\quad(l\ge0).
\]
Thus $y_2=y+sx$. Write $t=s-1$ and $\tau=t^2$. We use
$1-\tau=2t$, $1+\tau^2=6\tau$, $0<t<.415$ and $0<\tau<.172$.

On sequences indexed from zero let $S$ shift to the right with a zero
inserted, and put $(Ru)_l=u_{l+1}$. Write $e$ for the unit vector at
zero and $Eu=u_0 e$. The operators for this section are
\[
  4T_{\dd}=S+R-2I,\qquad 4T_{\nn}=S+R-2I+E.
\]
A prime denotes one pair of steps. The recurrences are
\begin{equation}\label{twostep}
\begin{aligned}
 x'&=x+y/t+\beta_0,&
 y'&=\tau x/2-t\beta_0-\alpha_0/2,\\
 \alpha'&=T_{\dd}\alpha+xe/4,&
 \beta'&=T_{\nn}\beta+ye/2.
\end{aligned}
\end{equation}
Indeed, after $A_1$ the coordinates $x_1,y_0,y_2$ are respectively
$y,x+y/t+\beta_0,x+y+\beta_0$. The next $y_1$ is
$(x-\alpha_0)/2+y_0-c(y_0+y_2)$ using these intermediate values.
On ray $0$ the intermediate pair starting at $2l$ has both entries
$(-1)^l(\alpha_{l-1}-\alpha_l)/2$ with $\alpha_{-1}=x$.
On ray $1$ the pair starting at $2l+1$ has first entry
$(-\beta_l+\beta_{l+1})/2$ and opposite second entry.
Applying $A_0$ gives the last two recurrences, including the boundary
values $(x-2\alpha_0+\alpha_1)/4$ and $(2y-\beta_0+\beta_1)/4$.

From the initial state define the scalar
\begin{equation}\label{limit}
 L=(4-2s)x+2s\left(y-2\tau\sum_{l\ge0}\tau^l\alpha_l\right).
\end{equation}
Keep $L$ fixed during all pairs of steps and write
$X=x-L$ and $a_l=\alpha_l-\tau^{l+1}L$. The subtracted state
$(L,0,(\tau^{l+1}L)_{l\ge0},0)$ is fixed by \eqref{twostep}, so
$(X,y,a,\beta)$ obeys the same recurrences. Superscripts $(n)$ indicate
the state after $n$ pairs, with no superscript for the initial state
in estimates.

\begin{lemma}\label{heatbound}
Assume $|X|\le1.12$, $|y|\le1$, and the componentwise bounds
\begin{equation}\label{inputs}
 \begin{array}{c|cccc}
  l&0&1&2&l\ge3\\\hline
 |a_l|&.31&.09&.045&.037\\
 |\beta_l|&.35&.10&.045&.037
 \end{array}
\end{equation}
on the initial state. For every $n\ge250$,
\begin{equation}\label{heatout}
 \begin{gathered}
 |X^{(n)}|<.005,\qquad |y^{(n)}|<.005,\\
 |a_l^{(n)}|,\ |\beta_l^{(n)}|<
 \begin{cases}.014& l=0,1,\\ .045& l\ge2.\end{cases}
 \end{gathered}
\end{equation}
\end{lemma}

\subsection{Separating the two boundary variables}

For any current state define
\begin{equation}\label{pm}
 h=(I-\tau R)^{-1}a,\qquad
 G=2t h+\beta,\qquad
 M=-2a+(I-\tau S)^{-1}(2\tau Xe-4t\beta).
\end{equation}
These inverses are geometric series on bounded sequences. In particular
$h_l=\sum_{k\ge0}\tau^k a_{l+k}$. All states considered here are bounded
at each finite time by \eqref{twostep}.

\begin{lemma}\label{separate}
At every pair of steps we have
\begin{equation}\label{change}
 y=2\tau h_0-tX,\qquad X'=G_0,\qquad 4y'=M_0,\qquad
 G'=T_{\nn}G,\qquad M'=T_{\dd}M.
\end{equation}
\end{lemma}
\begin{proof}
At time zero the first equality follows by inserting
$h_0=\sum_{l\ge0}\tau^l\alpha_l-\tau L/(1-\tau^2)$ in \eqref{limit}
and using $t-2\tau^2/(1-\tau^2)=1/(2s)$.
Assume this equality at the current step. Equation~\eqref{twostep}
then gives $X'=G_0$ and $4y'=M_0$. Since $RS=I$ and $SR=I-E$,
\[
 4h'=4T_{\dd}h+(\tau h_0+X)e.
\]
Indeed, apply $I-\tau R$ to the right side to obtain $4T_{\dd}a+Xe$.
Taking the zeroth entry gives
\[
 4(2\tau h'_0-tX')
 =2\tau h_1+(2\tau^2-12\tau)h_0+2\tau X-4t\beta_0
 =4y',
\]
where $h_0-\tau h_1=a_0$. This proves the induction. Also
\[
 4G'-4T_{\nn}G=\bigl(2t(\tau-1)h_0+2tX+2y\bigr)e=0.
\]

For the last identity put $D=4T_{\dd}$ and $H=I-\tau S$.
Then $HD=DH+\tau E$, and
$HM=-2Ha+2\tau Xe-4t\beta$. Applying the same formula to $M'$,
using $De=Se-2e$, gives
\begin{align*}
 H(4M'-DM)
 &=4HM'-DHM-\tau EM\\
 &=\bigl((-2+4\tau)X+8\tau X'-4t\beta_0-8ty
                   -2\tau a_0-\tau M_0\bigr)e\\
 &=\bigl((-2+12\tau-2\tau^2)X+(8\tau/t-8t)y
                   +(8\tau-4t+4t\tau)\beta_0\bigr)e=0.
\end{align*}
Here the last substitution uses $X'=X+y/t+\beta_0$ and
$M_0=-2a_0+2\tau X-4t\beta_0$. Since $H$ is invertible this proves the
claim.
\end{proof}

\subsection{Propagation from the boundary}

Write $d_m(l)=(T_{\dd}^m e)_l$ and $f_m(l)=(T_{\nn}^m e)_l$. For
$m,l,k\ge0$ the following convolution has a simple form.
\begin{equation}\label{convolution}
  \sum_{j=0}^{m-1}d_{m-1-j}(l)f_j(k)=4f_m(l+k+1).
\end{equation}
Both sides vanish for $m=0$. To increment $m$ apply $T_{\dd}$ in $l$
and add $e_l f_m(k)$. On the right, the index $l+k+1$ is positive
so the interior recurrence applies, and the added term supplies the
missing neighbor at $l=0$. This proves \eqref{convolution} by induction.
Interchanging $l,k$ and reversing the sum gives the same identity with
$d$ and $f$ exchanged on the left.

Set $m=n-1$ for $n\ge1$. Symmetry of the matrices and
Lemma~\ref{separate} give the first line below. Iterating the ray
recurrences gives the other two lines.
\begin{equation}\label{solution}
\begin{aligned}
 X^{(n)}&=\sum_k f_m(k)G_k,\qquad
 y^{(n)}=\tfrac14\sum_k d_m(k)M_k,\\
 a_l^{(n)}&=(T_{\dd}^n a)_l+\tfrac14d_m(l)X
                 +\sum_k f_m(l+k+1)G_k,\\
 \beta_l^{(n)}&=(T_{\nn}^n\beta)_l+\tfrac12 f_m(l)y
                 +\tfrac12\sum_k f_m(l+k+1)M_k .
\end{aligned}
\end{equation}
For example, the initial source in $a$ gives $d_m(l)X/4$, and the
later sources give
\[
 \frac14\sum_{j=0}^{m-1} d_{m-1-j}(l)\sum_k f_j(k)G_k
 =\sum_k f_m(l+k+1)G_k.
\]
Here the equality is \eqref{convolution}. For $\beta$
the source is $y^{(j+1)}/2=\sum_k d_j(k)M_k/8$ after the initial step.
All kernel sums here are finite because the matrices are tridiagonal.

\subsection{Uniform bounds}

For $j\in\Z$ let $b_n(j)=4^{-n}\binom{2n}{n-j}$, taken as zero outside
$[-n,n]$. The reflection formulas are
\begin{equation}\label{reflection}
\begin{aligned}
 (T_{\dd}^n)_{l,k}
   &=(-1)^{n+l+k}\bigl[b_n(l-k)-b_n(l+k+2)\bigr],\\
 (T_{\nn}^n)_{l,k}
   &=(-1)^{n+l+k}\bigl[b_n(l-k)-b_n(l+k+1)\bigr].
\end{aligned}
\end{equation}
The brackets start at $\mathbf1_{\{l=k\}}$ and evolve at interior
points by averaging with weights $(1,2,1)/4$, by Pascal's rule. At
$l=-1$ the first bracket is zero and the second is the negative of its
value at $l=0$. This gives respectively $2/4$ and $1/4$ on the boundary
diagonal before restoring the sign. Both brackets are nonnegative since
$b_n$ is even and nonincreasing on the nonnegative integers.

For $n\ge249$,
\begin{equation}\label{differences}
 \max_j b_n(j)<.036,\qquad
 \max_j |b_n(j)-b_n(j+1)|<.002.
\end{equation}
Both $b_n$ and its signed first difference evolve by the same averaging
on $\Z$, so their suprema in absolute value cannot increase. It suffices to
check $n=249$. The first maximum occurs at $0$. For $0\le j<249$ the
ratio of the next positive difference to the current one is
\[
 \frac{(2j+3)(249-j)}{(2j+1)(249+j+2)}.
\]
It exceeds one exactly for $2(j+1)^2<250$, so the second maximum occurs
at $j=11$ on the nonnegative half-line. The two integer comparisons are
\[
 250\binom{498}{249}<9\cdot4^{249},\qquad
 500\left(\binom{498}{238}-\binom{498}{237}\right)<4^{249}.
\]
They may be checked starting at $B_0=1$ and forming
$B_{i+1}=B_i(498-i)/(i+1)$ for $0\le i<249$.

For $m\ge249$ it follows by \eqref{reflection} and telescoping that
\begin{align*}
 \|d_m\|_\infty&<.004,& \|d_m\|_1&=b_m(0)+b_m(1)<.072,\\
 \|f_m\|_\infty&<.002,& \|f_m\|_1&=b_m(0)<.036 .
\end{align*}
For either $T=T_{\dd},T_{\nn}$ and $n\ge249$ we also have
\begin{equation}\label{rows}
 |(T^n)_{l,k}|\le .002(2k+2),\qquad
 \sum_k |(T^n)_{l,k}|\le \eta_l=\min(1,.036(2l+2)).
\end{equation}
The first estimate sums at most $2k+2$ adjacent differences. The second
sums the larger bracket in \eqref{reflection}, leaving
$\sum_{j=-l-1}^{l} b_n(j)$ from a distribution of total mass one.

\begin{proof}[Proof of Lemma~\ref{heatbound}]
Clip each entry of $a,\beta$ to $[-.037,.037]$. The absolute remainders
are bounded respectively by
\[
  (.273,.053,.008,0,\ldots),\qquad (.313,.063,.008,0,\ldots),
\]
of combined $\ell^1$ norm $.718$. Both geometric inverses in \eqref{pm}
have operator norm at most $1/(1-\tau)$ on $\ell^\infty$ and $\ell^1$,
by summing the norms of the shifts. Since $1-\tau=2t$, the sequence
$G$ splits into a part bounded by $.074$ and a remainder of $\ell^1$
norm at most $.718$. For $M$ these bounds are $.148$ and
$2\cdot.718+t\cdot1.12<1.901$, placing the term from $X$ in the
remainder.

Take $n\ge250$ so $m=n-1\ge249$. In \eqref{solution} use the absolute
kernel sum against the bounded part and the kernel supremum against the
remainder. The same bounds apply to shifted sums. We get
\begin{align*}
 |X^{(n)}|&\le .036\cdot.074+.002\cdot.718=.00410,\\
 |y^{(n)}|&\le (.072\cdot.148+.004\cdot1.901)/4=.004565 .
\end{align*}
By \eqref{rows},
\begin{align*}
 |(T_{\dd}^n a)_l|&\le .037\eta_l+.002(2\cdot.273+4\cdot.053+6\cdot.008)
                     =.037\eta_l+.001612,\\
 |(T_{\nn}^n\beta)_l|&\le .037\eta_l+.002(2\cdot.313+4\cdot.063+6\cdot.008)
                     =.037\eta_l+.001852 .
\end{align*}
Adding the boundary contributions in \eqref{solution} yields
\begin{align*}
 |a_l^{(n)}|&\le .037\eta_l+.001612+.00112+.00410,\\
 |\beta_l^{(n)}|&\le .037\eta_l+.001852+.001
                        +(.036\cdot.148+.002\cdot1.901)/2 .
\end{align*}
Since $\eta_l\le .144$ for $l=0,1$ and $\eta_l\le1$ always,
these are the bounds in \eqref{heatout}.
\end{proof}

\section{The return after a long stretch}\label{long}

We finish Proposition~\ref{return} for $m\ge502$. Again normalize $q(z)=1$.
For $j=0$ take one preliminary alternating step $P_1$ and for $j=1$
take none. Call the resulting state $z^*$. Its direction is $1$ in
either case. With fixed labels the next steps alternate $A_1,A_0$.
There are at least $250$ complete pairs and possibly one final single
step.

\subsection{Input to the kernel estimate}

Here and below an expression $[a,b]$ in a formula for a state denotes a
fresh independent variable in this interval. Write $I(r)=[-r,r]$.
The initial seven variables and the remaining ray pairs for $z$ are as
in \eqref{box} at $q=1$. Perform the preliminary step if required by $j$,
keeping all coordinates as affine expressions in those variables.
All entries at depths at least six in $z^*$ have absolute value at most
$.035$, by the half-sum rule. Read $x,y,\alpha,\beta$ from $z^*$ as
in Section~\ref{heat}. Form
\begin{equation}\label{truncation}
 \widehat L=(4-2s)x+2sy-4s\tau\sum_{l=0}^{5}\tau^l\alpha_l+I(.000002).
\end{equation}
This includes the actual $L$ in \eqref{limit}, since the omitted part is
bounded by $4s\tau^7\cdot.035/(1-\tau)<.000002$.

For both initial directions the following are the finite input checks.
In each inequality the lower and upper bounds are verified by
\eqref{minimum}. Write $\widehat a_l=\alpha_l-\tau^{l+1}\widehat L$.
\begin{equation}\label{inputchecks}
\begin{gathered}
 .68\le\widehat L\le1.56,\qquad
 |x-\widehat L|\le1.12,\qquad |y|\le.37,\\
 (|\widehat a_0|,|\widehat a_1|,|\widehat a_2|)\le(.31,.09,.045),\\
 (|\beta_0|,|\beta_1|,|\beta_2|)\le(.35,.10,.045).
\end{gathered}
\end{equation}
For $l\ge3$ the required bound follows from
$.035+1.56\tau^4<.037$. Thus the true initial state satisfies all
hypotheses of Lemma~\ref{heatbound}.

\subsection{Output after the pairs}

Define an enclosing state $Z$ for the end of the complete pairs.
Keep the same affine expression $\widehat L$ throughout. Preserve the
entire ray of index $2$ $(r_{2,h}(z^*))_{h\ge0}$, including its root.
Use
\begin{equation}\label{enclosing}
\begin{aligned}
 x_0&=\widehat L+I(.005),& y_1&=I(.005),&
 y_0&=0,\quad y_2=y_1+sx_0,\\
 r_{0,2l+1}&=(-1)^l\bigl(\tau^{l+1}\widehat L+I(\rho_l)\bigr),&
 r_{1,2l}&=I(\rho_l),&
 \rho_l&=\begin{cases}.014&l\le1,\\ .045&l\ge2.\end{cases}
\end{aligned}
\end{equation}
Use \eqref{shape} for the paired entries. Here $Z$ is a coordinatewise
enclosure, so it need not itself have finite support. All matrix evaluations
on it use finite rows.
By Lemma~\ref{heatbound} the actual state is included, with the truncation
variable chosen to give $\widehat L=L$. The other errors can be varied
independently for upper and lower bounds. In particular we need no
information about their dependence on the original state. The retained
ray and $\widehat L$ still use the same original variables.

With no remaining single step the current direction is $d=1$, so put
$u=Z$ and $w=P_1u$. With one remaining step put $u=P_0Z$, giving
direction $d=0$ and $w=P_0u$. In each case $u$ is the state before
the turn and $w$ its output, with the most recent color always relabeled
as zero.

For clarity, the following loop specifies all the required output tests.
Each assertion is checked by minimizing its left side minus its right
side by \eqref{minimum}, with the variables of \eqref{truncation} and
\eqref{enclosing} included. Write $W_d=(R_d U,10000V)$ as a column.
\begin{center}
\begin{minipage}{.97\linewidth}
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
\textbf{for} $j=0,1$\\
\>Form $z$ from \eqref{box} at $q=1$ through depth $18$, completing each pair.\\
\>$z^*\gets P_1z$ if $j=0$, otherwise $z^*\gets z$.\\
\>Form $\widehat L$ by \eqref{truncation} and verify \eqref{inputchecks}.\\
\>Construct $Z$ by \eqref{enclosing} through depth $11$, retaining ray $2$ of $z^*$.\\
\>\textbf{for} $d=0,1$\\
\>\>$u\gets P_0 Z$ if $d=0$, otherwise $u\gets Z$. \quad $w\gets P_d u$.\\
\>\>\textbf{assert} $2q(u)\ge1$ and $q(w)\ge1.57$.\\
\>\>\textbf{assert} $W_d(w)-l_d q(w)\ge0$ and $h_d q(w)-W_d(w)\ge0$.\\
\>\>\textbf{for} $i=0,1,2$ and $b_i\le h\le9$\\
\>\>\>\textbf{assert} $.035q(w)\pm r_{i,h}(w)\ge0$ for both signs.
\end{tabbing}
\end{minipage}
\end{center}
Each matrix application needs at most one extra input depth. Thus depth
$11$ suffices for two steps followed by tests through depth $9$, and the
initial depth $18$ more than covers \eqref{truncation} and the preliminary
step. All assertions hold. For comparison, the table gives
approximate values of the smallest margin among the $14$ inequalities
for $W_d$ after division by $10000$ and the $34$ remaining ray inequalities.
Only the signs, checked by exact arithmetic, enter the proof.
\[
\begin{array}{c|cc}
 &d=0&d=1\\\hline
 j=0&.010281&.004589\\
 j=1&.009221&.012084
\end{array}
\]
It remains to check $w$ at depths at least ten. These entries use only
depths at least eight of $Z$. On the retained ray the inputs are bounded by
$.035$ in modulus, and on the other two rays by
$.045+1.56\tau^4<.052$. At most two steps of signed half-sums preserve
the latter bound, and $.052<.035\cdot1.57\le.035q(w)$. This proves
\eqref{box} at all depths. The two mass inequalities give $q(z_m)>0$
and $q(P_{d_m}z_m)>0$. Together with Section~\ref{short} this finishes
Proposition~\ref{return} and Theorem~\ref{main}.

\appendix
\section{Reproducing the finite certificates}\label{code}

All the data for the finite checks are in the paper. This appendix gives
arithmetic details for an independent implementation. Use
$s=\sqrt2$ throughout. A pair $(a,b)$ represents $a+bs$ with rational
$a,b$. The product of two such pairs is
$(ac+2bd,ad+bc)$ for inputs $(a,b),(c,d)$. One can clear any positive
common denominator before a sign test. If $a$ and $b$ have opposite
signs the sign is that of $a$ for $a^2>2b^2$ and that of $b$ otherwise,
since nonzero rational $a,b$ cannot satisfy equality.

\paragraph{Row updates for Section~\ref{short}.}
A finite row has coefficients $a_{u,h}$ on $r_{u,h}$ and $b_u$ on $y_u$,
with zero coefficients understood beyond its last stored depth. To avoid
denominators in the alternating loop, replace $g\gets gP_d$ by
$g\gets g(2P_d)$ for the direction in use, doubling the threshold too.
For $i=1+d$, $j=i+1$, $k=i-1$ modulo three, and $B_*=b_1+b_2$,
the new coefficient on $x_i$ is $2B_*$. The new coefficients on
$(y_i,y_j,y_k)$ are
\[
 \bigl(2(a_{0,0}+B_*)+s(b_2-b_1),\ sB_*,\ -sB_*\bigr).
\]
The other coefficients follow pairwise. For each old pair of coefficients
$(p,w)$, use the indicated new pair starting at the same depth.
\[
\begin{array}{cclc}
 \text{old ray}&\text{first depths}&\text{new ray}&\text{new pair}\\\hline
 0&1,3,5,\ldots&i&(p-w,p-w)\\
 1&0,2,4,\ldots&j&(p-w,p-w)\\
 2&0,2,4,\ldots&k&(p+w,-p-w)
\end{array}
\]
These are the transposes of twice the corresponding letter blocks, with
the relabeling undone. Pad any incomplete last pair with a zero before
each update. After $m$ such updates the threshold is multiplied by $2^m$.
If the final turn was also pulled back with the doubled operator, include
one further factor of two for that test. The support reaches at most depth
$9+m+1$ before the substitution of the box constraints.

For the minimum, substitute \eqref{recover} and \eqref{shape}, using
$(1+c)^{-1}=2-s$. In place of applying \eqref{minimum} to the
four components of $\xi$, one may enumerate their $16$ corners and
minimize the core contribution there, with $U=R_{d_0}^{-1}\xi$ for the
input box $d_0$. The remaining pairs use \eqref{minimum} separately.
In each pair add the coefficients for ray $2$ and subtract the second
coefficient from the first for rays $0,1$. Use the special intervals
for $V$ first, then $[-.035,.035]$ for each later pair.

\paragraph{Two integer checks in Section~\ref{heat}.}
For a second way to check \eqref{differences}, start with the one-entry
row $(1)$. At each of $498$ iterations replace the row by the sum of
the two rows obtained by adjoining one zero at the left and at the right,
respectively. Calling the resulting entries $B_0,\ldots,B_{498}$,
integer division gives
\[
 \left\lfloor\frac{10^6 B_{249}}{4^{249}}\right\rfloor=35736,\qquad
 \left\lfloor\frac{10^6(B_{238}-B_{237})}{4^{249}}\right\rfloor=1938.
\]
The two strict comparisons follow.

\paragraph{Affine tests for Section~\ref{long}.}
One may write each independent interval as its midpoint plus its radius
times a variable in $[-1,1]$. For a form with constant $a_0+b_0s$ and
coefficients $a_i+b_i s$ for $i>0$, take
\[
 a_0+b_0s-\sum_{i>0}|a_i+b_i s|
\]
as the minimum. Equivalently, evaluate the linear test at the center,
then with each variable separately set to $1$ and the others to zero.
Subtract from the center value the sum of the absolute changes.
Each test is affine since a state is normalized only at the initial box.
This procedure preserves the common variables of the retained ray and
$\widehat L$.

For a purely rational lower bound set $D=10^{40}$ and
$r=\lfloor\sqrt{2D^2}\rfloor/D$, using integer square root.
Because $0\le s-r<1/D$, a lower bound for the same minimum is
\[
 a_0+b_0r-\sum_{i>0}|a_i+b_i r|-\sum_{i\ge0}|b_i|/D .
\]
The last sum also accounts for the constant term.

\paragraph{Optional reproduction commands.}
The supplementary implementations of the two loops can be run with
Python~3.10 or later and its standard library. The second reads the box
parameters from \texttt{ray\_box.py} in its directory.
\begin{verbatim}
python -B routes/algebra/03_v1_box.py 502
python -B routes/bridge/long.py
\end{verbatim}
The first checks $40\,160$ strict inequalities. The second checks the
input and output bounds for both initial directions and both parities.
Its displayed decimal margins are for comparison only.

\section*{Scope of the Lean formalization}
The accompanying Lean~4 project targets Theorem~\ref{main}, including
the two probabilities of the distinguishing word and independence of the
two half-line $\sigma$-algebras. The construction uses the same word
laws, boxes and two-letter initialization. The argument for
Proposition~\ref{return} takes a different route for long stretches.
It treats up to $24$ alternating steps by finite inequalities. For at
least $25$ steps it takes one preliminary step if the initial direction
is $0$, then twelve pairs of alternating steps. Bounds at this point
are designed to be invariant under every further pair. A possible
remaining single step and the turn are handled separately.
The heat-kernel argument in Section~\ref{heat} is a paper proof.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.

\end{document}